\documentclass[11pt,letterpaper]{article}
\usepackage[left=1.08in,right=1.08in,top=1.04in,bottom=1.04in,headheight=15pt,headsep=19pt,footskip=30pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs,fancyhdr,tikz}
\definecolor{ink}{HTML}{162D43}
\definecolor{accent}{HTML}{00655D}
\usepackage[colorlinks=true,allcolors=accent,pdfauthor={Jacob H. Johnson},pdftitle={Goldbach numbers in intervals of length 0.526 log\texttwosuperior{} x under the Riemann hypothesis}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newcommand{\RR}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dt}{\mathrm d}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}

\newcommand{\para}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\newcommand{\code}[1]{{\small\texttt{#1}}}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\color{ink}\fontsize{20}{24}\selectfont\bfseries\boldmath
Goldbach numbers in intervals of length\\
$0.526\log^2 x$ under the Riemann hypothesis\par}
\vspace{8pt}
{\large Jacob H. Johnson\par}
\smallskip
{\small December 31, 2026}
\end{center}

\begin{abstract}
Assuming the Riemann hypothesis (RH), we prove that for every sufficiently large real $x$, a positive proportion of the even integers in $(x,x+0.526\log^2 x]$ each have $\gg x/\log^2 x$ representations as sums of two distinct odd primes. This holds uniformly after deleting any set of at most $x/(20000\log x)$ primes. For large $x$ this reduces the coefficient in Vynohradov's existence theorem from $1$ to $0.526$. We compare a triangular weight with its translate in a mean square over zeta zeros to obtain a variance bound with coefficient $7/8$. A sieve estimate and a convolution inequality then give $\gg x$ surviving representations in total. Under RH alone, our Lean 4 proof gives this total count and at least $(\log x)/10^{21}$ even integers with the stated multiplicity. A separate argument using Goldston's sieve estimates strengthens the latter bound to a positive proportion.
\end{abstract}

\section{Introduction}
The interval $(x,x+0.526\log^2 x]$ contains $0.263\log^2 x+O(1)$ even integers. Under RH, for all sufficiently large $x$, a fixed positive fraction of them have $\gg x/\log^2 x$ representations by distinct odd primes, even after we remove up to $x/(20000\log x)$ primes. By the prime number theorem, this allowance is asymptotic to $\pi(x)/20\,000$, where $\pi(x)$ counts primes up to $x$. The deletions may depend on $x$ and may be concentrated anywhere.

Write $H=0.526\log^2 x$ and $\mathcal T_x=(x,x+H]\cap 2\mathbb Z$, with $\log$ denoting the natural logarithm. For a finite set $D$ of nonnegative integers, put
\[
 R_D(n)=\#\{(p,q):p,q\text{ prime},\ 2<p<q,\ p,q\notin D,\ p+q=n\}.
\]
\begin{theorem}\label{thm:main}
Assume RH. For all sufficiently large real $x$ and every $D$ with $|D|\le x/(20000\log x)$, there are odd primes $p<q$ outside $D$ with $x<p+q\le x+0.526\log^2 x$. More precisely,
\begin{align}
 \sum_{n\in\mathcal T_x} R_D(n)&\ge\frac{x}{4\cdot10^{19}},\label{eq:aggregate}\\
 \#\left\{n\in\mathcal T_x:R_D(n)\ge\frac{x}{2\cdot10^{19}\log^2 x}\right\}
    &\ge \frac{\log x}{10^{21}}.\label{eq:targets}
\end{align}
\end{theorem}

\begin{corollary}[Positive proportion]\label{cor:density}
Under the hypotheses of Theorem~\ref{thm:main},
\[
  \#\left\{n\in\mathcal T_x:R_D(n)\ge\frac{x}{2\cdot10^{19}\log^2 x}\right\}
    \gg\log^2 x
\]
with an absolute implied constant.
\end{corollary}

Theorem~\ref{thm:main} is fully formalized in Lean~4 under RH. The proof of Corollary~\ref{cor:density} combines \eqref{eq:aggregate} with classical sieve estimates of Goldston \cite{goldston} and is outside the formalization.
\newpage

\subsection{Earlier work}
Under RH, Linnik \cite{linnik} obtained the interval length $O_\varepsilon(\log^{3+\varepsilon}x)$. K\'atai \cite{katai} and Montgomery and Vaughan \cite[Theorem~2]{mv} independently obtained the order $\log^2 x$. Goldston \cite{goldston} explained how a mean square for primes in short intervals enters Linnik's argument. Cully-Hugill and Dudek \cite[Theorem~2]{cd} and Chirre and Val{\aa}s Hagen \cite[Theorem~1]{ch} gave respective multiples $9696$ and $123$ valid for all $x\ge2$.

Hubbard \cite[Theorem~1.1]{hub} gives $2.19\log^2 x$ for $x\ge4$. Vynohradov \cite[Theorem~1 and Remark~2]{vyn} proves existence in $(x,x+\log^2 x]$ for all $x\ge r$, where $r>4$ satisfies $r+\log^2 r=6$. His argument uses relative intervals, positive-definite weights in the logarithmic variable and a first moment on a symmetric set. He Li independently obtained the first-moment refinement \cite{li}. Assuming RH and additional explicit estimates, Hubbard \cite{hubshort} gives $(\log x-2\log\log x)^2+\frac94\log x$, also with leading coefficient $1$.

For sufficiently large $x$, Theorem~\ref{thm:main} reduces the coefficient from $1$ to $0.526$ and allows deletions. The threshold is uniform in $D$, though we give no numerical value for it. Which even integers are represented may depend on $D$. The result leaves open the representation of a prescribed even integer.

Goldston \cite[Corollary~2 and \S5]{goldston} relates a mean count to the proportion of even numbers represented. Under RH, Pintz \cite[Theorem~2]{pintz} obtains a positive proportion with a weighted lower bound in intervals of length $C\log^2 x$ for a sufficiently large absolute $C$. Our Corollary~\ref{cor:density} gives many representations per integer at the fixed coefficient $0.526$, uniformly in the deletion set.

\subsection{Plan of the proof}
For $u_+=\max(u,0)$ define
\[
 g(u)=\tfrac32(1-\tfrac32|u|)_+,\qquad
 U_d(t)=\frac{1}{d\,t}\sum_p(\log p)\,g\!\left(\frac{\log(p/t)}{d}\right).
\]
Both $\int_{\RR}g$ and $\int_{\RR}g^2$ equal $1$. The parameter $d$ will be a constant multiple of $\log^2 x/x$. We compare two estimates for the same integral of $U_d^2$.
The upper bound in Section~\ref{sec:zero} uses RH. A wide triangle centered at $\log x$ detects the zero sum on the range of interest. Moving the triangle to the origin can only increase the integral. We can then subtract the contribution of the prime powers well to the left of $\log x$.

For the reverse bound assume that no acceptable sum exists in a slightly shorter interval. Spread the mass $\log p$ of each retained prime over an interval of length $\lfloor\log^{3/2}x\rfloor$ and clip the resulting density at $4$. Section~\ref{sec:sieve} shows that clipping costs $o(x)$ mass. Reflection forces a bound on the length occupied by the resulting density, including an allowance at the end of each component. Section~\ref{sec:component} turns that allowance into a lower bound on the squared norm after smoothing. Section~\ref{sec:geometry} compares the bounds. The small saving in length lets us count many pairs in Section~\ref{sec:count}.

The total count \eqref{eq:aggregate} is the key to the positive proportion. Let $B$ be the set in \eqref{eq:targets}. The integers in $\mathcal T_x\setminus B$ account for at most $(0.263+o(1))x/(2\cdot10^{19})$ representations, so $\sum_{n\in B}R_D(n)\gg x$. Since $R_D\le R_{\varnothing}$, Goldston's estimates and Cauchy--Schwarz give
\[
 x^2\ll\left(\sum_{n\in B}R_D(n)\right)^2
 \le |B|\sum_{n\in\mathcal T_x}R_{\varnothing}(n)^2
 \ll |B|\frac{x^2}{\log^2 x}.
\]
Thus the surviving representations must be spread over $\gg\log^2 x$ even integers.

\newpage
\section{A mean square from a translated triangle}\label{sec:zero}
\begin{prop}\label{prop:moment}
Assume RH. Fix $0<a<1$ and suppose $d\asymp\log^2 x/x$. Put $T=1/d$ and $L=\log T$. Then
\begin{equation}\label{eq:upper}
 \int_{ax}^x U_d(t)^2\,\dt t\le (1-a)x+\left(\tfrac78+o(1)\right)TL^2 .
\end{equation}
\end{prop}
\subsection{An integrated explicit formula}
Write $h=2d/3$ and $b_h(v)=(h-|v|)_+/h^2=Tg(Tv)$. Thus
$\int_{\RR} b_h=1$ and $\int_{\RR}b_h^2=T$.
Let $\Lambda$ denote the von Mangoldt function. Under RH write the nontrivial zeros as $\tfrac12+i\gamma$, including both signs and all multiplicities. Put
\[
  Z(v)=\sum_\gamma \left(\frac{\sin(h\gamma/2)}{h\gamma/2}\right)^2 e^{i\gamma v}.
\]
The series is absolutely and uniformly convergent for fixed $h$ by the usual zero count $N(t)=O(t\log t)$ for $t\ge2$. It is real and even. There is no zero at $1/2$, as is also clear from the alternating zeta series. For $v>0$, set
\[
 \lambda_k=2k+\tfrac12,\quad
 S(v)=\sum_{k\ge1}\frac{e^{-\lambda_k v}}{\lambda_k^2},\qquad
 R(v)=\sum_{n\ge2}\frac{\Lambda(n)}{\sqrt n}(v-\log n)_+.
\]
For absolute real constants $B,C_0$, the integrated explicit formula gives
\begin{equation}
  \Phi(v):=4e^{v/2}+B+C_0 v-S(v)-R(v)
            =-\sum_\gamma \frac{e^{i\gamma v}}{\gamma^2}.
  \label{eq:phi}
\end{equation}
Extend $\Phi$ evenly by continuity. Thus for every $v\in\RR$,
\begin{equation}
 Z(v)=\frac{\Phi(v+h)-2\Phi(v)+\Phi(v-h)}{h^2}.
 \label{eq:diff}
\end{equation}

\para{Derivation of \eqref{eq:phi}}
On $\Re s=1$, integrate
$-(\zeta'/\zeta)(\tfrac12+s)e^{vs}/s^2$ upwards with factor $1/(2\pi i)$. Termwise inversion gives $R(v)$, including zero weight at equality. Shift left across $s=1/2,0,i\gamma,-\lambda_k$. The respective residues contribute $4e^{v/2}$, an affine function, $\sum_\gamma e^{i\gamma v}/\gamma^2$, and $-S(v)$. For clarity, first stop at $\Re(\tfrac12+s)=-(2m+1)$ for fixed $m$. The usual contour bounds in the proof of the explicit formula \cite{dav} give heights $U\to\infty$ with $|\zeta'/\zeta|\ll_m\log^2 U$ on the horizontal sides. Indeed one can stay $\gg1/\log U$ from the ordinates by the unit-interval zero count, and use the local partial fraction formula. On the left vertical side the functional equation gives $O(\log(2+m+|\Im s|))$. The horizontal integrals vanish, and the left integral tends to zero as $m\to\infty$. This proves the identity with absolutely convergent residue sums.

\para{The central peak}
For all sufficiently small $h$ the prime sum $R(v)$ vanishes on $[0,2h]$.
For $0\le v\le2h$,
\[
 S(0)-S(v)=v\sum_{k\le1/h}\lambda_k^{-1}+O(h)
            =\tfrac12 v\log(1/h)+O(h).
\]
The Taylor errors contribute $O(v^2/h)$ and the tail $O(h)$. Thus
$\Phi(v)=\Phi(0)+\frac12|v|\log(1/h)+O(h)$ for $|v|\le2h$. Taking the second difference in \eqref{eq:diff} gives
\begin{equation}
 \begin{gathered} Z(v)=b_h(v)\log(1/h)+O(1/h)\quad(|v|\le h),\\
 \int_{-h}^h Z(v)^2\,\dt v=(1+o(1))TL^2 .
 \end{gathered}\label{eq:origin}
\end{equation}
Here the integrated error is $O(TL)$, since $\int_{\RR} b_h=1$ and $\log(1/h)=L+O(1)$.

\para{Outside the peak}
For $v\ge h$ the same difference gives
\begin{equation}
 \begin{gathered} Z(v)=m_h e^{v/2}-P(v)+O(1/v),\\
 P(v)=\sum_{n\ge2}\frac{\Lambda(n)}{\sqrt n}\,b_h(v-\log n),
 \quad m_h=\int_\RR b_h(t)e^{t/2}\,\dt t=1+O(h^2).
 \end{gathered}\label{eq:primes}
\end{equation}
Indeed the second difference of $S$ equals $\int_{-h}^h b_h(t)\sum_{k\ge1}e^{-\lambda_k(v+t)}\,\dt t$ by nonnegativity and the second difference formula for each summand. The series is at most $1/(2(v+t))$ for $v+t>0$. If $v\ge 2h$, this is $O(1/v)$. For $h\le v\le2h$ use $b_h(t)\le(t+h)/h^2$ to get $O(1/h)$ after integration.

\para{Prime number theorem}
Partial summation with $\theta(y)=\sum_{p\le y}\log p\sim y$ gives
\begin{equation}
 \sum_{n\le y}\frac{\Lambda(n)^2}{n}
     =\tfrac12\log^2 y+o(\log^2 y).
 \label{eq:pnt}
\end{equation}
The terms $n=p^j$ with $j\ge2$ contribute $O(1)$, by comparison with $\sum_{n\ge2}(\log n)^2/n^2$.
\subsection{The square integral below the transition}
For each fixed $0<b<1$, the pulses of $P$ meeting $[h,bL]$ are disjoint for large $T$. Their indices are $\le e^h T^b$, and consecutive logarithms there are separated by $\gg T^{-b}\gg h$. The pulse at $\log n$ is a translate of $b_h$ multiplied by $\Lambda(n)/\sqrt n$. Each full squared pulse contributes $T\Lambda(n)^2/n$. The end at $bL$ can cut at most one pulse, costing $O(T)$ since $(\log n)^2/n$ is bounded. From \eqref{eq:pnt},
\[
 \int_h^{bL} P(v)^2\,\dt v=(b^2/2+o(1))TL^2.
\]
The integral of the square of the other terms in \eqref{eq:primes} is $O(T^b+T)$. By Cauchy--Schwarz the preceding asymptotic holds for $Z$ as well. Subtracting at any two fixed endpoints and using step-function approximation shows that for continuous $w$ on $[0,b]$,
\begin{equation}
 \frac{1}{TL^2}\int_h^{bL} w(v/L)Z(v)^2\,\dt v
       \longrightarrow \int_0^b w(u)u\,\dt u .
 \label{eq:weak}
\end{equation}
The same assertion holds on fixed subintervals and for uniformly convergent families of weights, by the bounded normalized mass.

\subsection{Translation and subtraction}\label{sec:subtract}
Let $w(u)=(1-2|u|)_+$. Its Fourier transform
$\widehat w(\xi)=\int_{\RR}w(t)e^{-i\xi t}\,\dt t$
is nonnegative, since $w$ is twice the autocorrelation of the indicator of an interval of length $1/2$. Write $a_\gamma$ for the nonnegative coefficient of $e^{i\gamma v}$ in $Z(v)$, counting the zeros with multiplicity. Absolute convergence and $Z^2=|Z|^2$ give
\begin{align*}
 I(y)&:=\int_{\RR} w((v-y)/L) Z(v)^2\,\dt v\\
     &=L\sum_{\gamma,\gamma'}a_\gamma a_{\gamma'}
       \widehat w(L(\gamma-\gamma'))\cos((\gamma-\gamma')y)\le I(0).
\end{align*}
By \eqref{eq:origin}, the weight is $1+o(1)$ on the central peak at shift zero. By evenness and \eqref{eq:weak} on either side,
\[
 \frac{I(0)}{TL^2} \longrightarrow
       1+2\int_0^{1/2}u(1-2u)\,\dt u=1+\frac{2}{24}.
\]

Suppose now that $y/L\to1$, and fix $A>0$. The minimum of $w((v-y)/L)$ on $[y-A,y]$ tends to one. An upper bound on $I(y)$ alone would charge the entire preceding constant to this interval. To improve it we use a disjoint part of the same integral.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=5cm,y=1.62cm,font=\small]
\fill[ink!10] (-.5,0)--(0,1)--(.5,0)--cycle;
\fill[accent!20] (.5,0)--(1,1)--(1,0)--cycle;
\draw[->,thin] (-.61,0)--(1.64,0) node[right] {$u$};
\draw[ink,thick] (-.5,0)--(0,1)--(.5,0);
\draw[accent,thick] (.5,0)--(1,1)--(1.5,0);
\draw[dashed,thin] (0,0)--(0,1) (1,0)--(1,1);
\foreach \x/\t in {-.5/{-\tfrac12},0/{0},.5/{\tfrac12},1/{1},1.5/{\tfrac32}}
 \draw (\x,0)--(\x,-.04) node[below] {$\t$};
\node[above,ink] at (0,1) {$w(u)$};
\node[above,accent] at (1,1) {$w(u-1)$};
\node[accent] at (.845,.26) {$5/24$};
\end{tikzpicture}
\caption{Limiting weights in the variable $u=v/L$. The shaded left half of the translated triangle contributes $5/24$ when integrated against $u\,\dt u$. The target interval contracts to $u=1$.}\label{fig:tri}
\end{figure}

For $0<\varepsilon<1/2$, the interval $[L/2,(1-\varepsilon)L]$ lies strictly to the left of $[y-A,y]$ for large $T$. On the rescaled interval $[1/2,1-\varepsilon]$, the weights $w(u-y/L)$ converge uniformly to $2u-1$. Apply \eqref{eq:weak} with $b=1-\varepsilon$. The contribution divided by $TL^2$ tends to $\int_{1/2}^{1-\varepsilon}u(2u-1)\,\dt u$. Every other contribution is nonnegative. Subtract this one from the bound on $I(y)$, take the upper limit, then let $\varepsilon\downarrow0$. We obtain
\begin{equation}\label{eq:saving}
 \limsup_{T\to\infty}\frac{1}{TL^2}\int_{y-A}^y Z(v)^2\,\dt v
 \le 1+\frac{2}{24}-\frac{5}{24}=\frac78 .
\end{equation}
The argument uses the prime-power asymptotic only on closed subintervals below $u=1$.

\para{The coefficient at the transition}
The constant $7/8$ has a precedent in work of Carneiro, Chandee, Chirre and Milinovich \cite[Corollary~8 and Theorems~9--10]{cccm}. Under RH their bound for Montgomery's pair correlation function $F$ gives, for fixed $B>1$,
\[
 \limsup_{T\to\infty}\int_1^B F(\alpha,T)\,\dt\alpha
 \le \mathcal C^+(1,B)=\tfrac12\mathcal C_{\triangle}^+(2B)-1
 \ \longrightarrow\ \tfrac78\qquad(B\downarrow1).
\]
Here $\mathcal C_{\triangle}^+(2)=15/4$ and the bound is continuous from the right, by \cite[(2.25), (2.38)--(2.39)]{cccm}. This bounds integrated mass near $\alpha=1$. For the earlier use of translated triangles see Goldston and Gonek \cite[p.~615]{gg}. In \eqref{eq:saving} the rescaled density is $Z(Lu)^2/(TL)$, with both signs of the ordinates and a squared sinc weight on each zero. We give the comparison for this density directly because the pair correlation bound concerns a different weighting.

\newpage
\subsection{Return to the prime sum}
\begin{proof}[Proof of Proposition~\ref{prop:moment}]
Since $L=\log x-2\log\log x+O(1)$, we can use $y=\log x$, $A=-\log a$ in \eqref{eq:saving}. For
\[
 V(t)=\frac{P(\log t)}{\sqrt t}
 =\frac{1}{d\,t}\sum_{n\ge2}\Lambda(n)\sqrt{\frac{t}{n}}\,
                 g\left(\frac{\log(n/t)}d\right)
\]
the change of variables $v=\log t$ in \eqref{eq:primes} gives
\[
 \int_{ax}^x (V(t)-1)^2\,\dt t\le(\tfrac78+o(1))TL^2.
\]
Indeed, the Jacobian cancels the factor introduced by the square root. For $t=e^v$,
\[
 \int_{ax}^x(V(t)-1)^2\,\dt t
 =\int_{\log(ax)}^{\log x}
   \big|-Z(v)+(m_h-1)e^{v/2}+O(1/v)\big|^2\,\dt v .
\]
Here $\sqrt t\,(V(t)-1)=P(v)-e^{v/2}$. The error relative to $-Z(v)$ has square integral $O_a(h^4 x+1)=o(TL^2)$ since $TL^2\asymp x$. Cauchy--Schwarz controls the cross term.
The prime number theorem also gives $\int_{ax}^x V(t)\,\dt t=(1-a)x+o(x)$.
Each summand supported inside the interval integrates to $\Lambda(n)(1+O(h))$ by $v=\log t$. The endpoint strips have $O(hx+1)$ integers and contribute $O((hx+1)\log x)$.

For a nonzero summand, $|\log(n/t)|\le h$. Positivity gives $0\le U_d(t)\le e^{h/2}V(t)$. Expand $V^2=(V-1)^2+2V-1$ and integrate to obtain \eqref{eq:upper}.
\end{proof}

\section{A bound for the excess prime density}\label{sec:sieve}
We now control the mass lost by truncating a short average at four times its expected density. The estimate is unconditional.

\begin{lemma}\label{lem:sieve}
Set $r=\lfloor\log^{3/2} X\rfloor$. For fixed $0<a_0<b_0$, as $X\to\infty$,
\begin{equation}
 \frac{1}{X}\int_{a_0X}^{b_0X}
 \left(\frac{\theta(t+r)-\theta(t)}r-4\right)_+^2\,\dt t\longrightarrow0.
 \label{eq:cap}
\end{equation}

\end{lemma}
\begin{proof}
\emph{Sieve moments.}
Choose a smooth real $\chi$ supported in $[-1,1]$ with $\chi(0)=1$ and $c_\chi=\int_0^1|\chi'(u)|^2\,\dt u$ arbitrarily close to one. For instance, convolve $(1-|u|/(1-\tau))_+$ with a smooth mollifier of radius less than $\tau$, renormalize at zero and let $\tau$ tend to zero. The derivatives converge in $L^2$ to the derivative of $(1-|u|)_+$. Fix $0<\epsilon<1/4$ and put
\[
 R_0=\lfloor X\rfloor^{1/4-\epsilon},\qquad
 B_0(n)=\log R_0\left(\sum_{j\mid n}\mu(j)
            \chi\left(\frac{\log j}{\log R_0}\right)\right)^2 .
\]
This nonnegative periodic function equals $\log R_0$ at primes above $R_0$. Write $M$ for averaging over a full period and $\mu_0=MB_0$. Then
\begin{equation}
 \mu_0=c_\chi+o(1),\qquad M(B_0^2)\ll_\chi\log R_0.
 \label{eq:mom}
\end{equation}
Indeed, apply Green and Tao \cite[Lemma D.2 and Theorem D.3]{gt} to the single form $n$ with exponents $2$ and $4$, first on $[1,N]$ for $N=\lfloor X\rfloor^J$. A sufficiently large fixed integer $J$ makes $R_0$ a sufficiently small fixed power of $N$. The exponent in their notation is $\gamma=(1/4-\epsilon)/J$. The local factors are one and there are no exceptional primes. The volume factor after division by $N$ is $(N-1)/N$. In the fourth moment, $B_0^2$ has one extra factor $\log R_0$ relative to their normalization. Expanding either average changes it by $O_\chi(R_0^4\log^2 R_0/N)$ on passing to a period, since every divisor tuple imposes one progression.

\para{Moving averages}
Expand $B_0(n)=\sum_{m\le R_0^2} a_m\ind_{m\mid n}$. Only positive $m$ occur and $\sum_m|a_m|\ll_\chi R_0^2\log R_0$, by expansion. At any reduced frequency $j/q$ its Fourier coefficient is $c_q=\sum_{q\mid m}a_m/m$. For $q>1$, the sum of $\abs{\sum_{k=1}^r e^{2\pi i j k/q}}^2$ over reduced numerators is at most $qr$. Indeed full periods contribute zero, and if $s$ terms remain, summing over all $q$ numerators for those terms gives $qs\le qr$ by orthogonality. Hence, for $D_r(n)=r^{-1}\sum_{i=1}^r B_0(n+i)$, Parseval yields
\[
 M((D_r-\mu_0)^2)\le r^{-1}\sum_{2\le q\le R_0^2}q|c_q|^2
      \ll \frac{\log\log X}r M(B_0^2)=o(1),
\]
since $\sum_q\varphi(q)|c_q|^2=M(B_0^2)$ and $q/\varphi(q)\ll\log\log(3q)$ by Mertens' theorem.

\para{Transfer to the interval}
The same variance estimate holds for averaging over the integers of $[a_0X-1,b_0X]$. Each shifted pair of divisor conditions is empty or one progression and changes its average by $O_{a_0,b_0}(1/X)$. The coefficient bound above gives a total change of $O_\chi(R_0^4\log^2 R_0/X)=o(1)$, also covering the linear terms.
For $a_0 X\le t\le b_0 X$ and $n=\lfloor t\rfloor$, the prime density is at most $\log((b_0+1)X)D_r(n)/\log R_0$. The integer $r$ ensures that the primes in $(t,t+r]$ lie among $n+1,\ldots,n+r$. By the triangle inequality and the fact that $z\mapsto z_+$ is $1$-Lipschitz, the upper limit of its excess in normalized $L^2$ above $4$ is therefore at most
$\sqrt{b_0-a_0}(c_\chi/(1/4-\epsilon)-4)_+$. Let $c_\chi\to1$ and $\epsilon\downarrow0$ to obtain \eqref{eq:cap}.
\end{proof}
\section{A convolution bound with an endpoint term}\label{sec:component}
Set
\[
   C=4,\qquad v_0=2.26,\qquad \beta=0.57850 .
\]
All terminating decimals in the proof denote exact rationals. We need a bound with a cost proportional to the length of an interval and an additional fixed cost for its two ends. The cap in Lemma~\ref{lem:sieve} permits the following choice of that cost.

\begin{lemma}\label{lem:comp}
For every measurable $0\le f\le C$ supported on an interval of length $l\ge0$,
\begin{equation}
 \norm{g*f}_2^2\ge 2v_0\int_{\RR} f-v_0^2(l+\beta).
 \label{eq:component}
\end{equation}
\end{lemma}
\begin{proof}
Write $K=g*g$ and $A(t)=\int_t^\infty K(u)\,\dt u$. Use the three parameters
\[
       r_0=0.239,\qquad d_0=-0.014,\qquad h_0=0.49 .
\]
By translation use $[0,l]$. Introduce the signed measure
\[
 \nu=\ind_{[0,l]}(t)\,\dt t+r_0(\delta_0+\delta_l)
                   +d_0(\delta_{h_0}+\delta_{l-h_0})
\]
and put
$F(t)=A(t)-r_0K(t)-d_0K(t-h_0)$,
$G(t)=(2C/v_0)F(t)_+-F(t)$.
By symmetry $1-(K*\nu)(t)=F(t)+F(l-t)$ for all real $t$. The measure may have atoms outside $[0,l]$ if $l<h_0$. Expanding the inequality $\norm{g*(f-v_0\nu)}_2^2\ge0$ and using $\int f(1-K*\nu)\le C\int_0^l (1-K*\nu)_+$ gives
\[
 \norm{g*f}_2^2\ge 2v_0\int f-v_0^2\left[
  \int (K*\nu)\,\dt\nu+\frac{2C}{v_0}\int_0^l(1-K*\nu)_+\right].
\]
Evaluating $\int(K*\nu)\,\dt\nu$ on the interval and at the four atoms gives $l+D(l)-2\int_0^l F(t)\,\dt t$, where $D$ is given below. Subadditivity of the positive part bounds the bracket by $l+E(l)$, where
\begin{equation}
\begin{split}
 E(l)&=D(l)+2\int_0^l G(t)\,\dt t,\\
 D(l)&=2(r_0+d_0)-2r_0[F(0)+F(l)]-2d_0[F(h_0)+F(l-h_0)] .
\end{split}
\label{eq:E}
\end{equation}

\para{Interpolation}
Convolution of two tents gives, for $t\ge0$,
\[
 K(t)=\frac{(2-3t/2)_+^3-4(1-3t/2)_+^3}{4},
 \qquad A(t)=\frac{(2-3t/2)_+^4-4(1-3t/2)_+^4}{24}.
\]
Use $K(-t)=K(t)$ and $A(-t)=1-A(t)$. Thus $E$ is constant once $l\ge4/3+2h_0$, a threshold below $3$. On the two nonzero polynomial pieces, $|K|\le1$, $|K'|\le2$ and $|K''|\le7$. Therefore $|F'|\le1.51$ and $|F''|\le4$. The function $z\mapsto (2C/v_0)z_+-z$ is convex and $2.55$-Lipschitz. On a mesh of width $\Delta=1/400$, linear interpolation of $F$ errs by at most $4\Delta^2/8$, so $G$ lies at most $2.55\cdot4\Delta^2/8$ above its linear interpolant.
The derivative $E'$ is Lipschitz with constant at most
$8(|r_0|+|d_0|)+2\cdot2.55\cdot1.51<10$.
For $j=0,\ldots,1200$, let $l_j=j/400$. Initialize $S_0=0$ and set
\[
 S_{j+1}=S_j+\big[G(l_j)+G(l_{j+1})\big]/400 .
\]
The maximum of $D(l_j)+S_j$ for $0\le j\le1200$ occurs at $j=691$ and is
\[
 \frac{642539982756959369}{1110835200000000000}<0.57843 .
\]
The ancillary script \code{grid.py} evaluates these rational expressions. The Lean proof checks the upper bound by an integer recurrence. To pass to the continuum, use the linear interpolation error $M\Delta^2/8$ for a function with $M$-Lipschitz derivative. This follows by comparing with the quadratics of curvature $\pm M$ through the endpoint values. For $G$ use the one-sided estimate above, which avoids differentiating at its corners. The errors for twice the integral of $G$ up to a grid point and for interpolation of $E$ together are bounded by
\[
 (2\cdot3\cdot2.55\cdot4+10)\frac{\Delta^2}{8}<0.0000625 .
\]
Since $0.57843+0.0000625<\beta$, this proves \eqref{eq:component}.
\end{proof}

\section{Reflection and the size of the occupied set}\label{sec:geometry}
We first prove a slightly shorter interval result with a larger deletion allowance. We allow equal primes at this step.

\begin{prop}\label{prop:short}
Assume RH. Let $c=0.525999$, $\delta=54\cdot10^{-6}$ and $H_0=c\log^2 x$. For all sufficiently large $x$, every deletion of at most $\delta x/\log x$ integers leaves odd primes $p\le q$ satisfying $x<p+q\le x+H_0$.
\end{prop}

The constants in the preceding sections were chosen to make the following difference positive.
\begin{equation}\label{eq:margin}
  2v_0(1-\delta)-v_0^2/2-1-\frac78\frac{\beta}{c}
  =\frac{23804349551}{6574987500000}>0.0036 .
\end{equation}
The first two terms will come from the convolution bound and reflection. The last two terms come from Proposition~\ref{prop:moment}.

\begin{proof}
Suppose there is a sequence $x\to\infty$ with a deletion set for each $x$ leaving no such pair. Choose a small fixed $a>0$ with $a<1/8$, and write
\[
 d=\frac{H_0}{\beta x},\qquad r=\lfloor\log^{3/2}x\rfloor .
\]
Keep the undeleted primes in $[2ax,(1-2a)x]$, a set denoted by $\mathcal P$. Spread each mass $\log p$ over $[p-r/2,p+r/2]$ and set
\[
 P_0(z)=\min\!\left(4,\frac1r\sum_{p\in\mathcal P}
                (\log p)\ind_{\{|p-z|\le r/2\}}\right).
\]
The prime number theorem gives mass $(1-4a+o_a(1))x$ before deletions and clipping, and deletions cost at most $\delta x$. The spread density for all primes is the moving average in Lemma~\ref{lem:sieve} translated by $r/2$, almost everywhere. Apply that lemma on $[ax/2,2x]$ and use Cauchy--Schwarz to bound the clipping loss by $o_a(x)$. Thus
\begin{equation}\label{eq:mass}
                  \int P_0\ge(1-4a-\delta-o_a(1))x .
\end{equation}

\para{Comparison with the original smoothing}
Use a slightly smaller width $b=(1-\rho)d$ for the spread mass, where
$\rho=2r/(a x d)=o_a(1)$. For $p\in\mathcal P$ and $|z-p|\le r/2$, we have $z\ge ax$ for large $x$ and $|\log z-\log p|\le r/(a x)$. The formula for $g$ gives
\[
 (1-\rho)g\!\left(\frac{\log(z/t)}b\right)
 \le g\!\left(\frac{\log(p/t)}d\right)
 \qquad(t>0).
\]
Indeed $\frac32|\log z-\log p|/d\le\rho$, so the inequality holds before taking the positive parts. Averaging over the spread intervals and using positivity yields
\begin{equation}\label{eq:comparison}
 U_0(t):=\frac1{b\,t}\int_0^\infty
             g\!\left(\frac{\log(z/t)}b\right)P_0(z)\,\dt z
      \le (1-\rho)^{-2}U_d(t) .
\end{equation}

\para{From relative widths to a fixed interval}
Put $x'=x+r$, $A=(x+H_0-r)/x'$ and $\beta'=b^{-1}\log A=\beta+o_a(1)$. Let $\mathcal O$ consist of $t>0$ for which $(t,At]$ meets $\{P_0>0\}$. The support of $P_0$ puts $\mathcal O$ inside $(0,x')$. In the logarithmic coordinate $b^{-1}\log(t/x)$ these windows all have length $\beta'$. In the original coordinate their lengths vary with $t$ and their sum at reflected points is constant.
\[
       (A-1)t+(A-1)(x'-t)=(A-1)x'=H_0-2r .
\]
Equivalently, the sum of their two half-widths is $(H_0-2r)/2$. Ignoring the spread for a moment, $r=0$ gives $A-1=H_0/x=\beta d$ and the half-width identity
\[
       \frac{\beta d}{2}t+\frac{\beta d}{2}(x-t)=\frac{H_0}{2}.
\]
These are the windows used for reflection. The tent in $U_d$ has its own logarithmic radius $2d/3$.

For the actual $r$, if $t,x'-t\in\mathcal O$, choose spread positions $z,z'$ in the two windows. Then
\[
       x+r=x'<z+z'\le Ax'=x+H_0-r .
\]
Each prime is within $r/2$ of its position. Consequently $x<p+q\le x+H_0$, even if the underlying primes coincide. Our assumption excludes this. The sets $\mathcal O$ and $x'-\mathcal O$ are disjoint subsets of $(0,x')$ of equal measure, so
\begin{equation}\label{eq:reflect}
             |\mathcal O|\le x'/2 .
\end{equation}

\para{Components and the Jacobian}
Write $u=b^{-1}\log(t/x)$ and $f(u)=P_0(xe^{bu})$. The set where $f>0$ is a finite union of intervals. Join successive intervals separated by gaps of length at most $\beta'$, retaining the value zero in each gap. Write $f_i$ for the restrictions of $f$ to the resulting components, with spans $[l_i,r_i]$, extended by zero. The enlarged intervals $[l_i-\beta',r_i]$ are disjoint up to endpoints. Their union corresponds to $\mathcal O$ in the $u$ coordinate up to endpoints, so
\[
 b x\sum_i\int_{l_i-\beta'}^{r_i}e^{b u}\,\dt u=|\mathcal O|.
\]
To apply Lemma~\ref{lem:comp} with the exponential Jacobian, let $f_{i,s}=f_i\ind_{[s,\infty)}$. Then
\[
 \int_\RR e^{b u}(g*f_i)^2(u)\,\dt u
 \ge e^{-2b/3}\int_{-\infty}^{r_i} b e^{b s}\norm{g*f_{i,s}}_2^2\,\dt s .
\]
Indeed at each $u$, $(g*f_{i,s})(u)$ vanishes for $s>u+2/3$ and is bounded above by $(g*f_i)(u)$. Integrate first in $s$ and use nonnegativity.

For $s\le r_i$ apply Lemma~\ref{lem:comp} on $[\max(l_i,s),r_i]$. Interchanging the mass integrals yields
\[
 \int_{-\infty}^{r_i}b e^{b s}\int f_{i,s}(u)\,\dt u\,\dt s
     =\int e^{b u}f_i(u)\,\dt u .
\]
The corresponding length term satisfies
\begin{align*}
 &\int_{-\infty}^{r_i} b e^{b s}(r_i-\max(l_i,s)+\beta)\,\dt s\\
 &\qquad=\int_{l_i}^{r_i} e^{b u}\,\dt u+\beta e^{b r_i}
   \le (1+o_a(1))\int_{l_i-\beta'}^{r_i}e^{b u}\,\dt u .
\end{align*}
The estimate is uniform in the span. To see this, write
$\beta e^{b r_i}=\beta b\int_{l_i}^{r_i}e^{b u}\,\dt u+\beta e^{b l_i}$
and use $\beta b/(1-e^{-b\beta'})=1+o_a(1)$ for the second term.

\para{The lower bound}
After substituting $z=t e^{b y}$, the smoothed density in \eqref{eq:comparison} becomes
\[
 U_0(t)=\int_{\RR} g(y)e^{b y}f(u+y)\,\dt y
                \ge e^{-2b/3}(g*f)(u).
\]
The support of this smoothing lies inside $[ax,x]$ for large $x$ by the choice of $\mathcal P$. Square the bound, drop the nonnegative cross terms between components and use $\dt t=b x e^{b u}\,\dt u$. The preceding estimates give
\begin{align*}
 \int_{ax}^x U_0(t)^2\,\dt t
 &\ge e^{-2b}\left[2v_0\int P_0-v_0^2(1+o_a(1))|\mathcal O|\right]\\
 &\ge \left[2v_0(1-4a-\delta)-v_0^2/2-o_a(1)\right]x ,
\end{align*}
where we have used \eqref{eq:mass} and \eqref{eq:reflect}. On the other hand,
$TL^2/x=(\beta/c)(\log T/\log x)^2\to\beta/c$.
By \eqref{eq:comparison} and Proposition~\ref{prop:moment}, the integral is at most
$(1-a+\frac78\beta/c+o_a(1))x$. This contradicts \eqref{eq:margin} for small enough fixed $a$ and all sufficiently large $x$.
\end{proof}

\section{Counting surviving representations}\label{sec:count}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Write $z=\log x$ and $\mathcal T=\mathcal T_x$. Use the shorter length $H_0$ from Proposition~\ref{prop:short}, which leaves a difference $H-H_0=10^{-6}z^2$.
Fix any $D$ as in the statement. We first prove \eqref{eq:aggregate}. Set
\[
 s=\lfloor 10^{-6}z^2\rfloor,\qquad
 J=\lfloor 10^{-13}z\rfloor,\qquad
 m=\lfloor 10^{-6}x/z\rfloor .
\]
Partition $[0,x+H]$ into the cells $[js,(j+1)s)$ intersected with
this interval, for integers $j\ge0$. There are at most
$4\cdot10^6 x/z^2$ nonempty cells for large $x$.
In each cell mark the largest $J$ surviving odd primes, or all of them
if fewer survive. Let $S$ be the set of marked primes. Then
$|S|\le 4\cdot10^{-7}x/z$, and every unmarked surviving odd prime $q$
in the interval has at least $J$ larger surviving odd primes in $(q,q+s]$.

Let $A$ consist of the primes occurring as the smaller summand in at least
$J$ of the pairs counted above. If $|A|<m$, then
\[
 |D\cup S\cup A|\le(50+0.4+1)10^{-6}x/z<54\cdot10^{-6}x/z .
\]
Apply Proposition~\ref{prop:short} with this enlarged deletion set.
For the resulting $p\le q$, each of the $J$ larger primes $t$ just
identified avoids the original $D$ and satisfies
$x<p+t\le x+H_0+s\le x+H$. Since $p<t$, these pairs force $p\in A$,
a contradiction. Thus $|A|\ge m$. Each pair has a unique smaller
summand, so the total is at least $mJ\ge x/(4\cdot10^{19})$, using
$\lfloor u\rfloor\ge u/2$ for $u\ge2$.

Finally let $B=\{n\in\mathcal T:R_D(n)\ge x/(2\cdot10^{19}z^2)\}$.
For fixed $n$, the larger summands are distinct primes in $(x/2,2x]$.
Each has logarithm at least $z/2$ for large $x$, and the prime number
theorem gives $\theta(2x)\le4x$. Hence $R_D(n)\le8x/z$.
Since $|\mathcal T|\le H/2+1\le0.3z^2$, we obtain
\[
 \frac{25x}{10^{21}}
 \le \sum_{n\in\mathcal T}R_D(n)
 \le \frac{15x}{10^{21}}+|B|\frac{8x}{z}.
\]
In particular $|B|\ge (\log x)/10^{21}$, uniformly in $D$. This is \eqref{eq:targets}, and \eqref{eq:aggregate} already ensures the existence of a surviving pair.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:density}]
Keep $z=\log x$ and $B$ as above. The contribution from outside $B$ is at most $15x/10^{21}$, so \eqref{eq:aggregate} gives
$\sum_{n\in B}R_D(n)\ge 10x/10^{21}$.
For even $n$ put
\[
 \mathfrak S(n)=2\prod_{p>2}\left(1-\frac1{(p-1)^2}\right)
                    \prod_{\substack{p\mid n\\p>2}}\frac{p-1}{p-2}.
\]
The upper-bound sieve for Goldbach representations and the second moment of the singular series give
\[
 R_D(n)\le R_{\varnothing}(n)\ll \mathfrak S(n)\frac{x}{z^2}
 \quad (n\in\mathcal T_x),\qquad
 \sum_{n\in\mathcal T_x}\mathfrak S(n)^2\ll H+z^2 .
\]
For the first estimate see Goldston \cite[p.~292, proof of Corollary~2]{goldston}, which bounds even the full ordered count. The second is \cite[p.~293, (26)]{goldston} with $N=\lfloor x\rfloor$ and $K=\lceil H\rceil+1$, setting the series to zero at odd integers. Both estimates are unconditional. The extra hypotheses of Goldston's Corollary~2 itself are unnecessary here. Cauchy--Schwarz gives
\[
 x^2\ll \left(\sum_{n\in B}R_D(n)\right)^2
 \le |B|\sum_{n\in\mathcal T_x}R_D(n)^2
 \ll |B|\frac{x^2}{z^4}(H+z^2).
\]
As $H=0.526z^2$, this proves $|B|\gg z^2$ with all constants independent of $D$.
\end{proof}

\clearpage
\section{Formal verification}\label{sec:formal}
The ancillary directory \code{anc/} contains a Lean~4 proof of Theorem~\ref{thm:main}. The three main declarations in \code{Goldbach/RH526.lean} each take Mathlib's \code{RiemannHypothesis} as their sole hypothesis. The eventual quantifier over real $x$ precedes the universal quantifier over finite sets $D$ of natural numbers. The coefficient in the code is the rational $263/500$.

\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Conclusion & Lean declaration\\
\midrule
Surviving prime pair & \code{Goldbach.RH526.interval}\\
Total count \eqref{eq:aggregate} & \code{Goldbach.RH526.aggregate}\\
Number of targets \eqref{eq:targets} & \code{Goldbach.RH526.represented}\\
\bottomrule
\end{tabular}
\end{center}
The function \code{Goldbach.count} records an unordered pair by its smaller summand. The set \code{Goldbach.targets} tests evenness and both endpoints, with the lower endpoint excluded. The formalization stops at \eqref{eq:targets}. It does not include the sieve argument for Corollary~\ref{cor:density}.

\para{The original target}
In the namespace \code{Goldbach.Shift526}, the file \code{Goldbach/Shift526.lean} defines \code{Conclusion}. The file \code{Goldbach/AverageAudit.lean} proves that exact proposition by direct application.
\begin{quote}\small
\begin{verbatim}
theorem interval_of_rh (rh : _root_.RiemannHypothesis) : Conclusion :=
  Goldbach.RH526.interval rh
\end{verbatim}
\end{quote}
This application requires no conversion lemma or additional hypothesis. It preserves $2<p<q$, both exclusions from $D$, the strict lower endpoint, the weak upper endpoint and the uniform threshold. The file \code{AxiomsAverage.log} prints the definitions, the statements and their axiom reports. In particular, the original assumptions about averaging shifts do not occur in the type of \code{interval\_of\_rh}.

\subsection{Finite estimates in the formal proof}
Write $z=\log x$, $a=10^{-7}$, $\epsilon=10^{-6}$ and $R=\beta/c$. With $d=z^2/(Rx)$ the product $dx$ lies in $[z^2/2,2z^2]$. Let $Z_*$ be the sum of Section~\ref{sec:zero} restricted to $|\gamma|\le x^3$ and write $S_*(v)=Z_*(z+v)$. The theorems \code{TentFormula.shoulder\_signal} and \code{CapFour.approx\_signal} in the namespace \code{Goldbach} give, for sufficiently large $x$,
\[
  \int_{\log a}^0 S_*(v)^2\,\dt v\le0.876 R x,\qquad
  \big|\sqrt t\,(V(t)-1)+S_*(\log(t/x))\big|\le 10^{-12}\sqrt x
  \quad(ax\le t\le x).
\]
The proof allows $0.877$ in the next step to absorb errors. With $v=\log(t/x)$ and $\dt v=\dt t/t$, the triangle inequality gives
\[
 \int_{ax}^x(V(t)-1)^2\,\dt t
 \le \big(\sqrt{0.876 R}+10^{-12}\sqrt{\log(1/a)}\big)^2x
 \le (0.877R+a)x .
\]
Lean obtains the last bound by a pointwise quadratic inequality. Let $V_1$ denote $V$ with $\sqrt{t/n}$ replaced by $1$. On the support of the tent the two weights differ by a factor at most $B=1+10^{-9}$ in either direction for large $x$. The first moment $\int_{ax}^x V_1(t)\,\dt t\le(1+3a)x$, together with $U_d\le BV$ and $V\le BV_1$, gives
\[
 \int_{ax}^x U_d(t)^2\,\dt t
 \le B^2\big[0.877R+a+2B(1+3a)-(1-a)\big]x
 \le (1+0.877R+\epsilon)x .
\]

The formal sieve argument uses product weights. Its auxiliary scale $Y_s=x^{5/6}$ is chosen to keep every modulus at most
\[
   Y_s^{3/5-2\eta}=x^{1/2-5\eta/3}\le x^{1/2-\eta},
   \qquad \eta=10^{-11}.
\]
The theorem \code{CapFour.overflow\_bound} bounds the integrated excess above $4$ on $[ax,x]$ by $ax$. This suffices in place of the limit in Section~\ref{sec:sieve}. Some imported files discuss a dispersion estimate of Matom\"aki \cite{matomaki}. No such estimate is assumed for Theorem~\ref{thm:main}.

The inequality \code{CapFour.component\_four} has the constants of Lemma~\ref{lem:comp}. With $s=\lfloor\epsilon z^2\rfloor$, Lean uses the width $H-s$ in the reflection step, where $H_0\le H-s<H_0+1$. The bounds in \code{CapFour.robust\_of\_inputs} imply that after at most $54\epsilon x/z$ deletions the occupied set $\mathcal O_*$ satisfies
\[
 2v_0(1-6a-55\epsilon)x
 \le (1+0.877R+2\epsilon)x+v_0^2(|\mathcal O_*|+\epsilon x).
\]
Thus $|\mathcal O_*|>0.500275x>(x+r)/2$ since $r\le\epsilon x$. Reflection supplies a pair with $p+q+s\le x+H$. This is exactly the reserve needed in Section~\ref{sec:count}.

\subsection{Reproduction}
Use Lean~4.19.0, Mathlib v4.19.0 and Python~3.9 or later. From \code{anc/} run
\begin{quote}\small
\begin{verbatim}
lake update
lake exe cache get
lake env python3 check.py
lake env python3 check.py --full
python3 grid.py
\end{verbatim}
\end{quote}
The first two commands prepare dependencies. The next two checks are alternatives. The default checks the interval proof alone. The full check includes the original target and the earlier work on shifts. Both build from local source in a fresh directory and run \code{Replay526.lean} against precompiled external dependencies, including Mathlib. The last command checks the grid and numerical margins independently with rational arithmetic.

\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Kernel replay log & Local modules & Distinct declarations & Theorems\\
\midrule
\code{ReplayRH.log} & 232 & 4,472 & 3,290\\
\code{ReplayAverage.log} & 587 & 7,299 & 5,587\\
\bottomrule
\end{tabular}
\end{center}
The second run includes the first set of modules. The three results and the check against \code{Conclusion} use no project-local axioms or proof placeholders. Their axiom reports list only \code{propext}, \code{Classical.choice} and \code{Quot.sound}. RH is an explicit argument. As in \code{Lean.Replay}, unsafe and partial declarations are excluded from the replay.

\para{Source credits}
The formalization uses work of the contributors to \href{https://github.com/AlexKontorovich/PrimeNumberTheoremAnd}{\code{PrimeNumberTheoremAnd}}, including its prime number theorem and sieve developments. The file \code{Eta.lean} adapts an argument from \href{https://github.com/constantterm/gln}{\code{constantterm/gln}}. Exact revisions, modifications and third-party license texts appear in \code{anc/LICENSE}.

\para{Use of AI}
Jacob H. Johnson directed the investigation and selected the problem and scope of this paper. OpenAI ChatGPT and Codex were used extensively to develop the arguments, search the literature, write and revise the manuscript, produce Lean proofs and checking programs, and review the calculations. The kernel checks apply to the formal statements. They do not constitute independent peer review of the paper.

\end{document}